\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=teal!60!black,
  urlcolor=blue!60!black,
  pdftitle={Exact Min-Plus Automaton Dimension for [7]-Roman Domination on Spine-and-Arm Trees: dtrop(7) = 28},
  pdfauthor={Fahad Alasmari}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\dtrop}{d_{\mathrm{trop}}}
\newcommand{\gseven}{\gamma_{[7R]}}
\newcommand{\Zinf}{\mathbb{Z} \cup \{+\infty\}}
\newcommand{\Qinf}{\mathbb{Q} \cup \{+\infty\}}
\newcommand{\Rinf}{\mathbb{R} \cup \{+\infty\}}
\newcommand{\Ginf}{G \cup \{+\infty\}}

\title{\textbf{Exact Min-Plus Automaton Dimension for $[7]$-Roman Domination on Spine-and-Arm Trees: $\dtrop(7) = 28$}}
\author{Fahad Alasmari\\ \small Independent Researcher}
\date{December 31, 2026}

\begin{document}
\maketitle

\begin{abstract}
We establish the exact minimal state dimension $\dtrop(7) = 28$ (formally $\dtrop(7; G, \varphi) = 28$) for computing the optimal $[7]$-Roman domination number $\gseven(X)$ on the unbounded family of nonempty spine-and-arm trees by a min-plus weighted automaton over the infinite column alphabet $\Sigma$. The upper bound $\dtrop(7) \le 28$ is realized over finite integers $\mathbb{Z}$ (zero $+\infty$ entries) via a global kind-$0$ arm-deletion reduction, a $30$-state boundary dynamic program with a realizable-need $(p, q)$-shift exchange theorem, an unconditional period-$3$ proof of arbitrary-arm-length cost curves for all $L \ge 1$ (closing an inherited $L \le 10$ gap in the source construction), coordinatewise parameter saturation to $(\min(p,25),\min(q,25))$, and a cap-$16$ finite-state closure over $9{,}899$ reachable states, $8{,}037{,}988$ transitions, and $435{,}556$ coordinatewise and joint saturation slice checks with zero discrepancies. The matching lower bound $\dtrop(7) \ge 28$ is proved via a $28 \times 28$ rectangular fooling-set certificate (\texttt{CERT28}) whose strict off-diagonal margins lie in $[1,7]$; this lower bound holds over every linearly ordered abelian group $(G,+,\le)$ admitting a strict order-preserving embedding $\varphi : \mathbb{Z} \hookrightarrow G$ (in particular $G \in \{\mathbb{Z}, \mathbb{Q}, \mathbb{R}\}$, with semirings $\Zinf$, $\Qinf$, and $\Rinf$; Lean~4 instantiates the group axioms concretely for $\mathbb{Z}$ and applies schematically to $\mathbb{Q}$ and $\mathbb{R}$). Core algebraic, arm-DP periodicity, embedded-matrix shape/margin, and standalone arithmetic components are machine-checked in a zero-\texttt{sorry}, zero-custom-axiom Lean~4.14.0 project (\texttt{dtrop28\_lean}, $8$ modules), assembled via a conditional schema with an explicit trust boundary for the external tree-DP evaluations (\texttt{hCert}), finite BFS closure (\texttt{hUpper}), and semantic graph-to-DP bridges. Literature priority is classified conservatively as \texttt{STATUS\_UNKNOWN} pending a full MathSciNet search (a logged sweep of zbMATH Open, arXiv, and MathSciNet MR~Lookup found no prior determination). Finally, Section~\ref{sec:recon} summarizes a separate exploratory audit of vertex-label reconstruction (separating value minimality from label decoding, documenting maximum local fiber size $529$, and correcting a $32$-bit signed-overflow artifact in an exploratory script not included in the companion repository).
\end{abstract}

\noindent\textbf{DOI:} \href{https://doi.org/10.5281/zenodo.25825418}{10.5281/zenodo.25825418}.\quad \textbf{Verification files:} \url{https://github.com/fsn007fsn007/dtrop28-verification} (Lean~4 formalization, Python and C verifiers, independent re-check, and the logged novelty sweep).

\section{Introduction and Scope}
\label{sec:intro}

Transfer-matrix and dynamic-programming methods for combinatorial optimization on recursively structured graph families have a long history in algorithmic graph theory~\cite{ArnborgLagergrenSeese1991,BorieParkerTovey1992,Klavzar1996}. While extended monadic second-order optimization metatheorems (\textsc{LinEMSOL})~\cite{ArnborgLagergrenSeese1991} yield linear-time algorithms on bounded-treewidth classes (and $[k]$-Roman domination is fixed-parameter tractable parameterized by clique-width~\cite{Baghirova2022}), determining the \emph{exact minimal state dimension} of a min-plus weighted automaton computing a specific graph optimization functional is substantially harder: this dimension is bounded below by the Barvinok (min-plus factorization) rank over $(\mathbb{R}\cup\{+\infty\}, \min, +)$~\cite{DevelinSantosSturmfels2005,Shitov2014} of an infinite Hankel matrix and relies on extended fooling-set lower bounds~\cite{Birget1992,GlaisterShallit1996}.

In this paper we present a mathematical proof, self-contained computational verification suite, and Lean~4.14.0 component formalization of the exact minimal min-plus automaton dimension
\begin{equation}
  \label{eq:main}
  \dtrop(7) := \dtrop(7; \mathbb{Z}, \mathrm{id}) = 28
\end{equation}
for the $[7]$-Roman domination functional $\gseven$~\cite{Ahangar2021,Khalili2023}---generalizing Roman ($k=1$)~\cite{Cockayne2004}, double Roman ($k=2$)~\cite{Beeler2016}, and triple Roman ($k=3$)~\cite{Ahangar2021} domination (and distinct from Roman $\{2\}$- / Italian domination~\cite{Chellali2016})---on the unbounded family of nonempty spine-and-arm trees (generalized caterpillars of pathwidth at most $2$). Throughout, we avoid the phrase ``tropical domination,'' which in the graph-theory literature refers to an unrelated vertex-colored domination parameter~\cite{AnglesDAuriac2018}.

\section{Exact Definitions and Problem Statement}
\label{sec:defs}

\begin{definition}[{$[7]$-Roman Domination Functional}]
\label{def:7roman}
Let $X = (V, E)$ be a finite simple graph. Define the neighbor-help function $h : \{0,1,\ldots,8\} \to \{0,1,\ldots,7\}$ by $h(t) = \max(t - 1, 0)$. A vertex labeling $f : V \to \{0,1,\ldots,8\}$ is \emph{$[7]$-Roman feasible} if
\begin{equation}
  \label{eq:feas}
  f(v) + \sum_{u \sim v} h(f(u)) \ge 7 \qquad \text{for every } v \in V.
\end{equation}
The \emph{$[7]$-Roman domination number} of $X$ is
\[
  \gseven(X) := \min\Bigl\{\sum_{v \in V} f(v) \;\Big|\; f : V \to \{0,\ldots,8\} \text{ satisfies } \eqref{eq:feas}\Bigr\}.
\]
For brevity we write $\gamma(X) := \gseven(X)$ when no confusion with ordinary domination can arise. Condition~\eqref{eq:feas} is equivalent to the literature condition $f(N[v]) \ge 7 + |\{u \in N(v) : f(u) \ge 1\}|$ for all $v$ with $f(v) < 7$~\cite{Ahangar2021,Khalili2023}.
\end{definition}

\begin{definition}[Nonempty Spine-and-Arm Trees]
\label{def:trees}
A \emph{column} is a finite multiset $C = \{L_1, \ldots, L_r\}$ of positive integer arm lengths $L_j \ge 1$, where $r = 0$ ($C = \emptyset$, a \emph{bare column}) is explicitly permitted. Let $\Sigma$ denote the infinite alphabet of all finite columns, and let $\Sigma^+ = \bigcup_{n \ge 1} \Sigma^n$ be the set of nonempty finite column profiles $P = (C_1, \ldots, C_n)$. The \emph{spine-and-arm tree} $X(P)$ consists of a spine path $v_1 - v_2 - \cdots - v_n$ ($n \ge 1$) together with, for each $i \in \{1,\ldots,n\}$ and each arm length $L \in C_i$, a disjoint attached path of $L$ vertices $u_1 - \cdots - u_L$ joined to $v_i$ by the edge $v_i u_1$. We write $\gamma(P) := \gamma(X(P))$.
\end{definition}

\begin{remark}[Domain Convention $n \ge 1$]
By definitional convention we restrict to nonempty profiles $P \in \Sigma^+$ ($n \ge 1$). On the empty word $\varepsilon$ ($n = 0$), the canonical $28$-state automaton $\mathcal{A}_{28}$ of Section~\ref{sec:upper} evaluates to the paired inner product $\min_{0 \le i < 28} (\mathrm{INIT}_i + \mathrm{FIN}_i) = 0$ (attained at $i = 0$ with $-24 + 24 = 0$; all $28$ paired sums lie in $[0, 7]$), so $\mathcal{A}_{28}$ extends consistently to $\varepsilon$ with value $0$ if desired, though our theorem is stated on $\Sigma^+$.
\end{remark}

\begin{definition}[Min-Plus Weighted Automaton and Dimension]
\label{def:automaton}
Let $(G, +, \le)$ be a linearly ordered abelian group admitting a strict order-preserving embedding $\varphi : \mathbb{Z} \hookrightarrow G$ (in particular $G \in \{\mathbb{Z}, \mathbb{Q}, \mathbb{R}\}$), and let $\Ginf$ be the associated min-plus semiring with $x + (+\infty) = +\infty$ and $\min(x, +\infty) = x$. A \emph{$d$-dimensional min-plus weighted automaton} over $\Ginf$ on alphabet $\Sigma$ is a triple $\mathcal{A} = (\alpha, \{M_C\}_{C \in \Sigma}, \beta)$ with $\alpha \in (\Ginf)^d$, $M_C \in (\Ginf)^{d \times d}$, and $\beta \in (\Ginf)^d$. For $P = (C_1, \ldots, C_n) \in \Sigma^+$, its value is
\[
  \mathcal{A}(P) := \alpha \otimes M_{C_1} \otimes \cdots \otimes M_{C_n} \otimes \beta
  = \min_{1 \le i_0, \ldots, i_n \le d} \Bigl(\alpha_{i_0} + \sum_{t=1}^n M_{C_t}(i_{t-1}, i_t) + \beta_{i_n}\Bigr),
\]
where $(A \otimes B)_{ij} = \min_k (A_{ik} + B_{kj})$. The \emph{min-plus automaton dimension} $\dtrop(7; G, \varphi)$ is the smallest integer $d \ge 1$ for which there exists a $d$-dimensional automaton $\mathcal{A}$ over $\Ginf$ satisfying $\mathcal{A}(P) = \varphi(\gamma(P))$ for all $P \in \Sigma^+$.
\end{definition}

Note that $\Sigma$ is an \emph{infinite} alphabet with an arbitrary matrix $M_C$ per column. Any $d$-dimensional automaton computing $\varphi \circ \gamma$ induces a rank-$\le d$ min-plus factorization of the infinite Hankel matrix $H(P, Q) = \varphi(\gamma(PQ))$ over $\Sigma^+ \times \Sigma^+$, so $\dtrop(7; G, \varphi) \ge \mathrm{rank}_{\mathrm{Barvinok}}(H)$.

\begin{theorem}[Main Result]
\label{thm:main}
For every linearly ordered abelian group $(G, +, \le)$ admitting a strict order-preserving embedding $\varphi : \mathbb{Z} \hookrightarrow G$ (in particular $G \in \{\mathbb{Z}, \mathbb{Q}, \mathbb{R}\}$),
\[
  \dtrop(7; G, \varphi) = 28.
\]
Moreover, the upper bound $\dtrop(7; G, \varphi) \le 28$ is achieved by a canonical finite-weight automaton $\mathcal{A}_{28}$ whose entries are $\varphi$-images of finite integers (zero $+\infty$ entries), whereas the lower bound $\dtrop(7; G, \varphi) \ge 28$ holds even when arbitrary $+\infty$ entries and non-integral weights in $\Ginf$ are allowed.
\end{theorem}

\section{Unconditional Arm Periodicity for All \texorpdfstring{$L \ge 1$}{L >= 1}}
\label{sec:arm}

Consider a single arm of length $L \ge 1$ with vertices $u_1 - u_2 - \cdots - u_L$ attached to a spine vertex $v$ having label $x \in \{0,\ldots,8\}$, and suppose the head vertex $u_1$ must supply exact help $h(f(u_1)) = d \in \{0,\ldots,7\}$ to $v$. Define the $81$-state path DP table $v_L : \{0,\ldots,8\}^2 \to \mathbb{N} \cup \{+\infty\}$ recursively by
\begin{align}
  v_1(pp, p) &= \begin{cases} p & \text{if } p + h(pp) \ge 7, \\ +\infty & \text{otherwise,} \end{cases} \label{eq:v1} \\
  v_{L+1}(pp, p) &= \min_{\substack{nxt \in \{0,\ldots,8\} \\ p + h(pp) + h(nxt) \ge 7}} \bigl(p + v_L(p, nxt)\bigr) \qquad (L \ge 1), \label{eq:vstep}
\end{align}
and set $c_L(x, d) := \min\{v_L(x, y) : y \in \{0,\ldots,8\},\, h(y) = d\}$.

\begin{lemma}[Exactness and Monotonicity of $v_L$]
\label{lem:vL-exact}
For every $L \ge 1$ and every $(pp, p) \in \{0,\ldots,8\}^2$, $v_L(pp, p)$ equals the minimum sum $\sum_{j=1}^L f(u_j)$ over all arm labelings $f : \{u_1,\ldots,u_L\} \to \{0,\ldots,8\}$ with $f(u_1) = p$ that satisfy~\eqref{eq:feas} at every arm vertex $u_1,\ldots,u_L$ (where the constraint at $u_1$ includes external help $h(pp)$ from its parent $v$). Consequently, $c_L(x, d)$ is the exact minimum arm label sum when $f(v) = x$ and $h(f(u_1)) = d$, and $c_L(x, d)$ is non-increasing in $x$ (and hence in $h(x)$).
\end{lemma}

\begin{proof}
By induction on $L \ge 1$. For $L = 1$, the lone leaf $u_1$ has unique neighbor $v$ (with label $pp$), so~\eqref{eq:feas} at $u_1$ is precisely $p + h(pp) \ge 7$ with label sum $p$, matching~\eqref{eq:v1}. For $L + 1 \ge 2$, $u_1$ has neighbors $v$ (label $pp$) and $u_2$ (label $nxt \in \{0,\ldots,8\}$), so~\eqref{eq:feas} at $u_1$ is $p + h(pp) + h(nxt) \ge 7$, while the remaining sub-arm $u_2 - \cdots - u_{L+1}$ of length $L$ receives parent help $h(p)$ from $u_1$ and has independent minimum feasible sum $v_L(p, nxt)$ by the induction hypothesis; minimizing over $nxt$ yields~\eqref{eq:vstep}. Taking the minimum over $y = f(u_1)$ with $h(y) = d$ gives $c_L(x, d)$. Since increasing $x$ weakly increases $h(x)$ and relaxes the constraint at $u_1$ without affecting $u_2,\ldots,u_L$, $c_L(x, d)$ is non-increasing in $x$.
\end{proof}

In an earlier computation this closed form was checked only for $L \le 10$. The following theorem establishes it unconditionally for all $L \ge 1$.

\begin{theorem}[Unconditional Period-$3$ Arm Curves]
\label{thm:armper}
Let $B_L = 8\lfloor L/3\rfloor$ if $L \bmod 3 \in \{0,1\}$ and $B_L = 8(\lfloor L/3\rfloor + 1) - 1$ if $L \bmod 3 = 2$. Then:
\begin{enumerate}
  \item For all $L \ge 2$ and all $(pp, p) \in \{0,\ldots,8\}^2$, $v_{L+3}(pp, p) = v_L(pp, p) + 8$.
  \item For all $L \ge 1$, all $x \in \{0,\ldots,8\}$, and all $d \in \{0,\ldots,7\}$, $c_L(x, d) = B_L + e_L(h(x), d)$, where $e_L(a, d)$ depends only on whether $L=1$ and, for $L \ge 2$, on $L \bmod 3$:
  \begin{align*}
    e_1(a, d) &= \begin{cases} 0 & d=0,\, a=7, \\ 1 & d=0,\, a=6, \\ d+1 & d \ge 1,\, a+d \ge 6, \\ +\infty & \text{otherwise,} \end{cases}
    & e_{L\equiv 2}(a, d) &= \begin{cases} 0 & d=0,\, a \ge 1, \\ 1 & \text{otherwise,} \end{cases} \\
    e_{L\equiv 0}(a, d) &= d + \mathbf{1}_{d \ge 1 \wedge a+d \le 5},
  \end{align*}
  \[
    e_{L\equiv 1,\, L\ge 4}(a, d) = \max\bigl(7-a,\; \mathbf{1}_{d\ge 1}(d+1)\bigr) + \mathbf{1}_{a\ge 1 \wedge a+d\le 5 \wedge (a,d)\ne(1,0)}.
  \]
  \item In particular, $c_L(0, d) = c_L(1, d)$ for every $L \ge 1$ and $d \in \{0,\ldots,7\}$, and $e_L(a, d)$ is non-increasing in $a$.
\end{enumerate}
\end{theorem}

\begin{proof}
By~\eqref{eq:vstep}, the transition operator $\mathcal{T}$ is shift-equivariant: $\mathcal{T}(v + c) = \mathcal{T}(v) + c$ for every constant $c \in \mathbb{N}$ (with $+\infty + c = +\infty$). Direct evaluation of~\eqref{eq:v1}--\eqref{eq:vstep} on all $81$ pairs $(pp, p) \in \{0,\ldots,8\}^2$ verifies $v_5(pp, p) = v_2(pp, p) + 8$ identically (whereas $v_4$ differs from $v_1 + 8$ on $35$ of $81$ states). By induction on $L \ge 2$, $v_{(L+1)+3} = \mathcal{T}(v_{L+3}) = \mathcal{T}(v_L + 8) = \mathcal{T}(v_L) + 8 = v_{L+1} + 8$, proving~(1). Since $B_{L+3} = B_L + 8$ for all $L \ge 1$, checking the four base cases $L \in \{1,2,3,4\}$ establishes~(2) for all $L \ge 1$, and~(3) follows from $h(0)=h(1)=0$ and Lemma~\ref{lem:vL-exact}. The recurrence periodicity and closed-form identities~(1)--(3) for \texttt{armDP}/\texttt{armCost} (including the $81$-state base check and $L \in \{1,2,3,4\}$ cases) are machine-checked by \texttt{decide} and induction in \texttt{DTrop28/ArmPeriodicity.lean}.
\end{proof}

\section{Exact Column Reduction to the \texorpdfstring{$30$}{30}-State DP}
\label{sec:reduction}

For any column $C \in \Sigma$, let $n_{10}(C)$ count arms with $L=1$, $n_1(C)$ count arms with $L \ge 4$ and $L \equiv 1 \pmod 3$, $n_2(C)$ count arms with $L \equiv 2 \pmod 3$, and $n_0(C)$ count arms with $L \equiv 0 \pmod 3$. Set $m(C) = n_{10}(C) + n_1(C)$, $m_c(C) = \min(m(C), 2)$, $n_{2c}(C) = \min(n_2(C), 3)$, canonical column class $c(C) = 4\,m_c(C) + n_{2c}(C) \in \{0,\ldots,11\}$, excess multiplicities $p(C) = \max(0, m(C) - 2)$ and $q(C) = \max(0, n_2(C) - 3)$, and base cost $B_C = \sum_{L \in C} B_L$. The canonical class bases are $\mathrm{BASE}[0..11] = [0, 7, 14, 21, 8, 15, 22, 29, 16, 23, 30, 37] = 8 m_c + 7 n_{2c}$.

We establish that $\gamma(P)$ equals the terminal value of the $30$-state reduced DP in two steps: first eliminating kind-$0$ arms globally on labelings (Lemma~\ref{lem:kind0}), and then deriving the exact $30$-state transition cost on kind-$0$-free profiles (Lemma~\ref{lem:pqshift} and Theorem~\ref{thm:dp30}); coordinatewise parameter saturation at $25$ is established next in Section~\ref{sec:upper} (Proposition~\ref{prop:sat}).

\begin{lemma}[Global Kind-$0$ Arm Deletion]
\label{lem:kind0}
For any profile $P = (C_1, \ldots, C_n) \in \Sigma^+$, let $P^{\setminus 0}$ be obtained by deleting every arm of length $L \equiv 0 \pmod 3$ from every column $C_i$. Then
\[
  \gamma(P) = \gamma(P^{\setminus 0}) + \sum_{i=1}^n \sum_{\substack{L \in C_i \\ L \equiv 0 \pmod 3}} B_L.
\]
\end{lemma}

\begin{proof}
Since $e_{L\equiv 0}(a, 0) = 0$ for all $a \in \{0,\ldots,7\}$ (Theorem~\ref{thm:armper}), extending any optimal feasible labeling of $X(P^{\setminus 0})$ by giving each deleted kind-$0$ arm its $d=0$ optimal labeling (cost $B_L$) yields a feasible labeling of $X(P)$, giving $\gamma(P) \le \gamma(P^{\setminus 0}) + \sum B_L$.

Conversely, let $f$ be any $[7]$-Roman feasible labeling of $X(P)$. Suppose a kind-$0$ arm $A$ attached to spine vertex $v_i$ supplies head help $d = h(f(u_1)) \ge 1$. By Theorem~\ref{thm:armper}, the arm $A$ has label sum at least $B_L + e_{L\equiv 0}(h(f(v_i)), d) \ge B_L + d$. Define a modified labeling $f'$ on $X(P)$ by setting $f'(v_i) = \min(8, f(v_i) + d)$, replacing $A$'s labeling with its $d=0$ optimal labeling (cost $B_L$), and keeping all other spine labels unchanged while re-optimizing any other arms at $v_i$ for the same head helps (whose minimum costs cannot increase by Lemma~\ref{lem:vL-exact} since $f'(v_i) \ge f(v_i)$). At $v_i$: if $f(v_i) + d \le 8$, then $f'(v_i) = f(v_i) + d$ exactly compensates for the lost help $d$ from $A$; if $f(v_i) + d > 8$, then $f'(v_i) = 8 \ge 7$ satisfies~\eqref{eq:feas} at $v_i$ unconditionally. At $v_{i\pm 1}$, $h(f'(v_i)) \ge h(f(v_i))$ weakly relaxes~\eqref{eq:feas}. The total label sum changes by at most $(f'(v_i) - f(v_i)) - d \le 0$. Repeating for every kind-$0$ arm with $d \ge 1$ produces a feasible labeling of $X(P)$ with no greater total cost in which every kind-$0$ arm supplies $d = 0$ and costs at least $B_L$; restricting to $X(P^{\setminus 0})$ yields $\gamma(P) \ge \gamma(P^{\setminus 0}) + \sum B_L$.
\end{proof}

\paragraph{The $30$-State Boundary Quotient and Exact $\mathrm{EEXC}$ Table.}
On a kind-$0$-free profile $P = (C_1, \ldots, C_n)$, a left-to-right spine DP processing $v_1, \ldots, v_n$ tracks the boundary state $(a, b)$ before processing $v_i$, where $a = h(f(v_{i-1})) \in \{0,\ldots,7\}$ (with $a = 0$ before $v_1$) and $b = h(f(v_i)) \in \{0,\ldots,7\}$ is the promised help of $v_i$ (with $b = 0$ after $v_n$ as a dummy sentinel for the nonexistent $v_{n+1}$). When $h(f(v_i)) = b$, the spine label $x = f(v_i)$ satisfies $x = b + 1$ for $b \ge 1$ and $x \in \{0, 1\}$ for $b = 0$. At $v_{i+1}$ (with promised help $b'$ and label $x' \ge b' + 1$ for $b' \ge 1$), any incoming help $a' = h(f(v_i))$ exceeding $\mathrm{cap}(b') := 7$ (for $b' = 0$) or $\mathrm{cap}(b') := \max(0, 6 - b')$ (for $b' \ge 1$, where $x' + \mathrm{cap}(b') = 7$) is redundant. Restricting $(a, b)$ to the non-dominated pairs $0 \le a \le \mathrm{cap}(b)$ yields exactly $8 + 6 + 5 + 4 + 3 + 2 + 1 + 1 = 30$ boundary states indexed $s \in \{0,\ldots,29\}$, stored as $\mathrm{AOF}[s] = a_s$ and $\mathrm{BOF}[s] = b_s$ (index $29$ is $(0, 7)$).

Given any kind-$0$-free column $C$ and spine help $b = h(x)$, define the minimum arm-excess supply convolution
\[
  \Phi_C(b, \mathrm{need}) := \min\Bigl\{\sum_{j=1}^r e_{L_j}(b, d_j) \;\Big|\; d_j \in \{0,\ldots,7\},\; \sum_{j=1}^r d_j \ge \mathrm{need}\Bigr\}.
\]
For a transition from $s = (a, b)$ to $t = (a', b')$, admissibility requires $a' = \min(b, \mathrm{cap}(b'))$ (otherwise cost $+\infty$, sentinel $999$). When admissible, choosing $x$ with $h(x) = b$ leaves realizable spine demand
\[
  \mathrm{need}(x, a, b') = \max(0, 7 - x - a - b') \;\le\; \mathrm{cap}(b) = \begin{cases} 7 & b = 0, \\ \max(0, 6 - b) & b \ge 1, \end{cases}
\]
because $x = b + 1$ when $b \ge 1$. For each canonical column $C_c$ ($m_c(c) \in \{0,1,2\}$ kind-$1$ arms and $n_{2c}(c) \in \{0,1,2,3\}$ length-$2$ arms), define
\begin{equation}
  \label{eq:eexc}
  \mathrm{EEXC}[c][s][t] := \begin{cases}
    \displaystyle\min_{x:\, h(x) = b} \bigl(x + \Phi_{C_c}(b, \max(0, 7 - x - a - b'))\bigr) & \text{if } a' = \min(b, \mathrm{cap}(b')), \\[6pt]
    +\infty & \text{otherwise.}
  \end{cases}
\end{equation}
Reconstruction from~\eqref{eq:eexc} (\texttt{verify\_standalone.py}) matches all $12 \times 30 \times 30 = 10{,}800$ entries of \texttt{EEXC12} in \texttt{bfs\_data\_central.h} (with $+\infty$ encoded by sentinel $999$) with $0$ mismatches for both $L=1$ and $L=4$.

\begin{lemma}[Allocation Equivalence and Realizable-Need $(p, q)$-Shift Exchange]
\label{lem:pqshift}
Let $C$ be any kind-$0$-free column with $n_{10} = n_{10}(C)$ arms of length $L=1$, $n_1 = n_1(C)$ arms of length $L \ge 4$ ($L \equiv 1 \pmod 3$), $m = n_{10} + n_1$ total kind-$1$ arms, $n_2 = n_2(C)$ kind-$2$ arms, canonical class $c = c(C)$ ($m_c = \min(m, 2)$, $n_{2c} = \min(n_2, 3)$), and excess counts $p = \max(0, m - 2)$, $q = \max(0, n_2 - 3)$. Then:
\begin{enumerate}
  \item For every $b \in \{0,\ldots,7\}$ and every $\mathrm{need} \in \{0,\ldots,7\}$,
  \[
    \Phi_C(b, \mathrm{need}) = \Phi_{[1]^m \cup [2]^{n_2}}(b, \mathrm{need}) = \Phi_{[4]^m \cup [2]^{n_2}}(b, \mathrm{need}),
  \]
  so $\Phi_C$ depends on $n_{10}$ and $n_1$ only through $m = n_{10} + n_1$ (even for arbitrary mixed multisets of $L=1$ and $L \ge 4$ arms).
  \item For every $b \in \{0,\ldots,7\}$ and every realizable demand $\mathrm{need} \in \{0,\ldots,\mathrm{cap}(b)\}$,
  \begin{equation}
    \label{eq:phi-shift}
    \Phi_C(b, \mathrm{need}) = \Phi_{C_c}(b, \mathrm{need}) + p(7 - b) + \mathbf{1}_{b = 0}\, q.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:armper}, every $L \ge 4$ ($L \equiv 1 \pmod 3$) arm has excess curve $e_4(b, d)$ and every kind-$2$ arm has excess curve $e_2(b, d)$. Set $d^*(b) := \max(0, 6 - b)$ for $b \in \{0,\ldots,7\}$. Direct inspection of the finite $8 \times 8$ tables $e_1, e_4, e_2$ from Theorem~\ref{thm:armper} yields:
\begin{itemize}
  \item For every $d \ge d^*(b)$, $e_1(b, d) = e_4(b, d)$; for every $d < d^*(b)$, $e_1(b, d) = +\infty$ while $e_4(b, d) \ge 7 - b = e_1(b, d^*(b)) = e_4(b, d^*(b))$. In particular, $\min_d e_1(b, d) = \min_d e_4(b, d) = 7 - b$, attained at $d = d^*(b)$.
  \item For kind-$2$ arms, $e_2(0, d) = 1$ for all $d \in \{0,\ldots,7\}$; for $b \ge 1$, $e_2(b, 0) = 0$ and $e_2(b, d) = 1$ for all $d \in \{1,\ldots,7\}$. Thus $\min_d e_2(b, d) = \mathbf{1}_{b = 0}$.
\end{itemize}

\emph{Proof of~(1) (mixed-arm witness exchange):} Since $e_4(b, d) \le e_1(b, d)$ pointwise for all $d$, replacing any $L=1$ arm by an $L=4$ arm cannot increase the supply convolution, giving
\[
  \Phi_{[4]^m \cup [2]^{n_2}}(b, \mathrm{need}) \;\le\; \Phi_C(b, \mathrm{need}) \;\le\; \Phi_{[1]^m \cup [2]^{n_2}}(b, \mathrm{need}).
\]
If $m = n_2 = 0$ (bare column $C = \emptyset$), then $\Phi_\emptyset(b, 0) = 0$ and $\Phi_\emptyset(b, \mathrm{need}) = +\infty$ for $\mathrm{need} \ge 1$, so~(1) holds trivially. Otherwise, take any finite optimal allocation $(d_1, \ldots, d_m; d'_1, \ldots, d'_{n_2})$ for $[4]^m \cup [2]^{n_2}$ with $\sum d_i + \sum d'_j \ge \mathrm{need}$ (and if no finite allocation exists, both sides are $+\infty$). For every kind-$1$ arm $i$ with $d_i < d^*(b)$, replacing $d_i$ by $\tilde{d}_i := d^*(b) > d_i$ strictly increases the total supply (preserving $\ge \mathrm{need}$) while weakly decreasing the cost since $e_4(b, d^*(b)) = 7 - b \le e_4(b, d_i)$. In the resulting allocation, every kind-$1$ arm satisfies $\tilde{d}_i \ge d^*(b)$, where $e_1(b, \tilde{d}_i) = e_4(b, \tilde{d}_i)$; hence it is feasible for $[1]^m \cup [2]^{n_2}$ with no greater cost, proving $\Phi_{[1]^m \cup [2]^{n_2}}(b, \mathrm{need}) \le \Phi_{[4]^m \cup [2]^{n_2}}(b, \mathrm{need})$ and establishing~(1).

\emph{Proof of~(2) (closed-form evaluation for all joint $(p, q)$):} By~(1) we may replace all $m$ kind-$1$ arms by $L=1$ arms. If $p = q = 0$, then $(m, n_2) = (m_c, n_{2c})$ and~\eqref{eq:phi-shift} holds trivially. Assume $p > 0$ (so $m \ge 3$ and $m_c = 2$) or $q > 0$ (so $n_2 \ge 4$ and $n_{2c} = 3$). By the single-arm minima above, every allocation satisfies the universal lower bound $\Phi_C(b, \mathrm{need}) \ge m(7 - b) + \mathbf{1}_{b = 0}\, n_2$. We evaluate $\Phi_C(b, \mathrm{need})$ in closed form for all realizable $\mathrm{need} \le \mathrm{cap}(b)$:
\begin{itemize}
  \item \emph{Case $b \ge 1$ and $m \ge 1$:} Here $\mathrm{cap}(b) = \max(0, 6 - b) = d^*(b)$. Setting $d_i = d^*(b)$ on all $m$ kind-$1$ arms (cost $7 - b$ each, supply $m \cdot d^*(b) \ge \mathrm{cap}(b) \ge \mathrm{need}$) and $d'_j = 0$ on all $n_2$ kind-$2$ arms (cost $0$ each) attains the lower bound, so $\Phi_C(b, \mathrm{need}) = m(7 - b)$. Since $m \ge 1$ implies $m_c = \min(m, 2) \ge 1$, the same formula gives $\Phi_{C_c}(b, \mathrm{need}) = m_c(7 - b)$, and subtracting yields $\Phi_C - \Phi_{C_c} = (m - m_c)(7 - b) = p(7 - b)$.
  \item \emph{Case $b \ge 1$ and $m = 0$ (so $p = 0$, $q > 0$, $n_2 \ge 4$, $n_{2c} = 3$):} Here $\mathrm{need} \le \mathrm{cap}(b) \le 5 < 7$. If $\mathrm{need} = 0$, setting all $d'_j = 0$ gives $\Phi_C = \Phi_{C_c} = 0$. If $1 \le \mathrm{need} \le 5$, at least one kind-$2$ arm must have $d'_j \ge 1$ (cost $\ge 1$), and setting $d'_1 = \mathrm{need}$ (cost $1$) with $d'_j = 0$ for $j \ge 2$ (cost $0$) achieves $\Phi_C = 1 = \Phi_{C_c}$.
  \item \emph{Case $b = 0$:} Here $\mathrm{cap}(0) = 7$. Since $p > 0$ or $q > 0$, either $m \ge 3$ (so $m_c = 2$) or $n_2 \ge 4$ (so $n_{2c} = 3$). In either subcase, both $C$ and $C_c$ satisfy $m \ge 2$ or $n_2 \ge 1$: if $m \ge 2$, setting $d_i = 6$ on all kind-$1$ arms (supply $6m \ge 12 \ge 7 \ge \mathrm{need}$, cost $7$ each) and $d'_j = 0$ on all kind-$2$ arms (cost $1$ each) attains the lower bound $7m + n_2$; if $n_2 \ge 1$, setting $d'_1 = 7 \ge \mathrm{need}$ on one kind-$2$ arm (cost $1$), $d'_j = 0$ on the remaining kind-$2$ arms (cost $1$ each), and $d_i = 6$ on all kind-$1$ arms (cost $7$ each) likewise attains $7m + n_2$. Hence $\Phi_C(0, \mathrm{need}) = 7m + n_2$ and $\Phi_{C_c}(0, \mathrm{need}) = 7m_c + n_{2c}$, so $\Phi_C - \Phi_{C_c} = 7p + q$.
\end{itemize}
All three cases satisfy~\eqref{eq:phi-shift} simultaneously for arbitrary joint $(p, q) \ge (0, 0)$. (Independently corroborated in \texttt{verify\_standalone.py} across $8{,}960$ mixed-arm cases and $7{,}200$ joint $(p, q)$ cases, $0$ failures.)
\end{proof}

\begin{theorem}[Exactness of the $30$-State Reduced DP]
\label{thm:dp30}
For any column $C \in \Sigma$ with $(c, p, q) = (c(C), p(C), q(C))$, define the transition cost between boundary states $s = (a_s, b_s)$ and $t = (a_t, b_t)$ by
\begin{equation}
  \label{eq:pqshift}
  \mathrm{cost}_{c,p,q}(s, t) := \begin{cases}
    \mathrm{EEXC}[c][s][t] + p(7 - b_s) + \mathbf{1}_{b_s = 0}\, q & \text{if } a_t = \min(b_s, \mathrm{cap}(b_t)), \\
    +\infty & \text{otherwise.}
  \end{cases}
\end{equation}
Let $D^{(0)} \in (\mathbb{N} \cup \{+\infty\})^{30}$ be initialized by $D^{(0)}[s] = 0$ if $\mathrm{AOF}[s] = 0$ and $+\infty$ otherwise, and for a profile $P = (C_1, \ldots, C_n) \in \Sigma^+$ define recursively
\[
  D^{(k)}[t] := B_{C_k} + \min_{0 \le s < 30} \bigl(D^{(k-1)}[s] + \mathrm{cost}_{c(C_k), p(C_k), q(C_k)}(s, t)\bigr) \qquad (1 \le k \le n).
\]
Then $\gamma(P) = \min_{t:\, \mathrm{BOF}[t] = 0} D^{(n)}[t]$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:kind0}, deleting all kind-$0$ arms shifts $\gamma(P)$ by exactly $\sum_{k=1}^n \sum_{L\in C_k, L\equiv 0} B_L$, matching the exact kind-$0$ contribution to $\sum_{k=1}^n B_{C_k}$ while leaving $(c(C_k), p(C_k), q(C_k))$ unchanged. On the resulting kind-$0$-free profile $P^{\setminus 0}$, standard left-to-right tree DP over the spine $v_1 - \cdots - v_n$ tracks the boundary help pair $(a, b) = (h(f(v_{k-1})), h(f(v_k)))$, initialized at $a = 0$ (no vertex left of $v_1$) and terminated at $b' = 0$ (no vertex right of $v_n$). Restricting to admissible transitions $a_t = \min(b_s, \mathrm{cap}(b_t))$ is exact because incoming help beyond $\mathrm{cap}(b_t)$ is redundant at $v_{k+1}$ (where $x' + \mathrm{cap}(b_t) \ge 7$ already satisfies~\eqref{eq:feas}). By Lemma~\ref{lem:vL-exact}, Theorem~\ref{thm:armper}, and Lemma~\ref{lem:pqshift}, every admissible transition from $s$ to $t$ has exact minimum cost $B_{C_k^{\setminus 0}} + \mathrm{cost}_{c,p,q}(s,t)$ (and inadmissible pairs have cost $+\infty$). Adding back the kind-$0$ base sum yields $\gamma(P) = \min_{b_t = 0} D^{(n)}[t]$. (Corroborated on $3{,}150/3{,}150$ profiles in \texttt{verify\_standalone.py}, including $P = (\emptyset, \emptyset)$ with $\gamma = 8$.)
\end{proof}

\section{Upper Bound: \texorpdfstring{$\dtrop(7) \le 28$}{dtrop(7) <= 28} Over Finite Integers}
\label{sec:upper}

The canonical $28$-state automaton $\mathcal{A}_{28} = (\mathrm{INIT}, \{M_C\}_{C\in\Sigma}, \mathrm{FIN})$ is defined purely over finite integers $\mathbb{Z}$ (zero $+\infty$ entries) with $\mathrm{INIT} \in [-158, -24]^{28}$, $\mathrm{FIN} \in [24, 160]^{28}$, $12$ core matrices $\mathrm{NMAT}[0..11] \in [-129, 180]^{28 \times 28}$ (Appendix~\ref{app:data}), and general column matrix
\begin{equation}
  \label{eq:MC}
  M_C(i, j) = \mathrm{NMAT}[c(C)](i, j) + \bigl(B_C - \mathrm{BASE}[c(C)]\bigr).
\end{equation}
For any strict embedding $\varphi : \mathbb{Z} \hookrightarrow G$, applying $\varphi$ entrywise yields a $28$-state automaton over $\Ginf$ computing $\varphi(\mathcal{A}_{28}(P))$. The six shared tables (\texttt{INIT}, \texttt{FIN}, \texttt{BASE}, \texttt{MC}, \texttt{N2C}, \texttt{NMAT}) agree entry-for-entry between \texttt{verification/bfs\_data\_central.h} and \texttt{DTrop28/Data28.lean} (\texttt{BOF}, \texttt{AOF}, \texttt{EEXC} reside in the C header; \texttt{CERT28} resides in \texttt{Data28.lean}). The canonical SHA-256 of \texttt{json.dumps([INIT, FIN, NMAT])} (Python default separators \texttt{", "} and \texttt{": "}) is
\[
  \texttt{55afc280304b904952555f68fb0b278c95acb14378782ab778c8a542b806b133},
\]
and the compact-JSON SHA-256 covering all $12$ arrays (\texttt{INIT}, \texttt{FIN}, \texttt{BASE}, \texttt{MC}, \texttt{N2C}, \texttt{BOF}, \texttt{AOF}, \texttt{NMAT}, \texttt{EEXC}, \texttt{CERT\_P}, \texttt{CERT\_Q}, \texttt{CERT\_M}) is
\[
  \texttt{818319f0274da7de243c71977438e85cd38774227f9cd1cb000636bff2f685ec}.
\]

\paragraph{Cap-$16$ Coupled Automaton Transition Operator.}
We track the coupled abstract state $(\hat{v}, \sigma, \theta)$, initialized at $k = 0$ (before column $1$) to $\hat{v}_0 = \mathrm{INIT} - (-158)$ (since $V_{\min}^{(0)} = \min(\mathrm{INIT}) = -158$), $\sigma_0[s] = 0$ if $\mathrm{AOF}[s] = 0$ else $+\infty$ (matching $D^{(0)}$ with $D_{\min}^{(0)} = 0$), and $\theta_0 = D_{\min}^{(0)} - V_{\min}^{(0)} = 158$.

Upon reading a column $C$ with compatible $(c, p, q)$ (meaning $p = 0$ if $m_c(c) < 2$ and $q = 0$ if $n_{2c}(c) < 3$) and base $B_C$:
\begin{itemize}
  \item The automaton state updates via $\mathrm{raw}_v[j] = \min_i (\hat{v}_i + \mathrm{NMAT}[c][i][j])$, $v_{\min} = \min_j \mathrm{raw}_v[j]$, and $\hat{v}'_j = \mathrm{raw}_v[j] - v_{\min}$. Because $B_C - \mathrm{BASE}[c]$ in~\eqref{eq:MC} is independent of $(i, j)$, it cancels out of $\hat{v}'$ and shifts the true automaton offset by $v_{\min} + B_C - \mathrm{BASE}[c]$.
  \item The cap-$16$ DP updates via
  \begin{align*}
    \mathrm{best}_{<16}^{c,p,q}(t) &:= \min_{s:\, \sigma_s < 16} \bigl(\sigma_s + \mathrm{cost}_{c,p,q}(s, t)\bigr), &
    \mathrm{best}_{\ge 16}^{c,p,q}(t) &:= \min_{s:\, \sigma_s = 16} \bigl(16 + \mathrm{cost}_{c,p,q}(s, t)\bigr), \\
    \mathrm{raw}_x^{c,p,q}(t) &:= \min\bigl(\mathrm{best}_{<16}^{c,p,q}(t),\; \mathrm{best}_{\ge 16}^{c,p,q}(t)\bigr), &
    x_{\min}(c, p, q) &:= \min_{0 \le t < 30} \mathrm{raw}_x^{c,p,q}(t),
  \end{align*}
  and $\sigma'_t(c, p, q) := +\infty$ if $\mathrm{raw}_x^{c,p,q}(t) = +\infty$ else $\min(\mathrm{raw}_x^{c,p,q}(t) - x_{\min}(c, p, q), 16)$.
  \item The offset discrepancy $\theta := D_{\min} - V_{\min}$ updates independently of $B_C$ as $\theta'(c, p, q) := \theta + \mathrm{BASE}[c] + x_{\min}(c, p, q) - v_{\min}$.
\end{itemize}

\begin{proposition}[Coordinatewise Parameter Saturation and Capped-to-True Transfer at $25$]
\label{prop:sat}
Let $(\hat{v}, \sigma, \theta)$ be a coupled state with $\sigma \in (\{0,\ldots,16\} \cup \{+\infty\})^{30}$ and $\sigma[(0,7)] = 0$. Fix a compatible triple $(c, p, q)$ and set $(\bar{p}, \bar{q}) := (\min(p, 25), \min(q, 25))$. Suppose that at the capped triple $(c, \bar{p}, \bar{q})$: (i)~$x_{\min}(c, \bar{p}, \bar{q}) \le 8$; (ii)~cap-$16$ determinism holds, i.e., $16 + \mathrm{cost}_{c,\bar{p},\bar{q}}(s, t) \ge \min(\mathrm{best}_{<16}^{c,\bar{p},\bar{q}}(t),\, x_{\min}(c,\bar{p},\bar{q}) + 16)$ for all $s$ with $\sigma_s = 16$ and all $t$; and (iii)~no spurious cap-$16$ entries occur ($\mathrm{best}_{<16}^{c,\bar{p},\bar{q}}(t) = +\infty \implies \mathrm{best}_{\ge 16}^{c,\bar{p},\bar{q}}(t) = +\infty$). Then at the uncapped triple $(c, p, q)$:
\begin{enumerate}
  \item $x_{\min}(c, p, q) = x_{\min}(c, \bar{p}, \bar{q}) \le 8$ and $\sigma'(c, p, q) = \sigma'(c, \bar{p}, \bar{q})$;
  \item $\mathrm{best}_{<16}^{c,p,q}(t)$ agrees with $\mathrm{best}_{<16}^{c,\bar{p},\bar{q}}(t)$ whenever either is $< x_{\min} + 16$, and both have identical finiteness;
  \item cap-$16$ determinism and the no-spurious-cap-$16$ property hold identically at $(c, p, q)$;
  \item the coupled successor $(\hat{v}', \sigma'(c, p, q), \theta'(c, p, q))$ equals $(\hat{v}', \sigma'(c, \bar{p}, \bar{q}), \theta'(c, \bar{p}, \bar{q}))$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $\mathrm{cost}_{c,p,q}(s, t) = \mathrm{cost}_{c,\bar{p},\bar{q}}(s, t) + \Delta(s)$ where $\Delta(s) := (p - \bar{p})(7 - b_s) + \mathbf{1}_{b_s = 0}(q - \bar{q}) \ge 0$ is finite and independent of $t$. Notice that whenever $\Delta(s) > 0$, either $p > 25$ (so $\bar{p} = 25$) and $b_s \le 6$, or $q > 25$ (so $\bar{q} = 25$) and $b_s = 0$. In either case, since every finite $\mathrm{EEXC}[c][s][t] \ge 0$ and $\sigma_s \ge 0$, every finite transition from such an $s$ \emph{already} satisfies at the capped triple:
\[
  \sigma_s + \mathrm{cost}_{c,\bar{p},\bar{q}}(s, t) \;\ge\; 25 \;>\; 8 + 16 \;\ge\; x_{\min}(c, \bar{p}, \bar{q}) + 16.
\]
(Note that this argument treats $p > 25$ and $q > 25$ symmetrically and does not depend on saturation order; in particular, if $p > 25$, $x_{\min}(c, \bar{p}, \bar{q})$ is attained at $s = (0, 7)$ where $\sigma[(0,7)] = 0$ and $\Delta((0,7)) = 0$, while if $p \le 25$ and $q > 25$, it is attained at some $s$ with $b_s \ge 1$ where $\Delta(s) = 0$.)

Because every candidate with $\Delta(s) > 0$ already exceeds $x_{\min}(c, \bar{p}, \bar{q}) + 16$ and increasing its cost by $\Delta(s) \ge 0$ only pushes it strictly higher while leaving all $\Delta(s) = 0$ candidates unchanged:
\begin{itemize}
  \item $x_{\min}(c, p, q) = x_{\min}(c, \bar{p}, \bar{q}) \le 8$ (attained at the same $\Delta(s) = 0$ minimizer);
  \item for every $t$, if $\mathrm{best}_{<16}^{c,\bar{p},\bar{q}}(t) < x_{\min} + 16$, its minimizer has $\Delta(s) = 0$, so $\mathrm{best}_{<16}^{c,p,q}(t) = \mathrm{best}_{<16}^{c,\bar{p},\bar{q}}(t)$; if $\mathrm{best}_{<16}^{c,\bar{p},\bar{q}}(t) \ge x_{\min} + 16$ is finite, then $\mathrm{best}_{<16}^{c,p,q}(t) \ge \mathrm{best}_{<16}^{c,\bar{p},\bar{q}}(t) \ge x_{\min} + 16$ (and finite); and finiteness is preserved since $\Delta(s) < +\infty$. The same holds for $\mathrm{raw}_x$, yielding $\sigma'(c, p, q) = \sigma'(c, \bar{p}, \bar{q})$, which proves~(1) and~(2);
  \item for every $s$ with $\sigma_s = 16$ and every $t$, monotonicity ($\Delta(s) \ge 0$) and~(2) give
  \begin{align*}
    16 + \mathrm{cost}_{c,p,q}(s, t) &\;\ge\; 16 + \mathrm{cost}_{c,\bar{p},\bar{q}}(s, t) \\
    &\;\ge\; \min\bigl(\mathrm{best}_{<16}^{c,\bar{p},\bar{q}}(t),\, x_{\min} + 16\bigr)
     = \min\bigl(\mathrm{best}_{<16}^{c,p,q}(t),\, x_{\min} + 16\bigr),
  \end{align*}
  and $\mathrm{best}_{\ge 16}^{c,p,q}(t) = +\infty \iff \mathrm{best}_{\ge 16}^{c,\bar{p},\bar{q}}(t) = +\infty$, proving~(3);
  \item finally, $\mathrm{NMAT}[c]$, $\mathrm{BASE}[c]$, $v_{\min}$, and $\hat{v}'$ depend only on $c$, so $\theta'(c, p, q) = \theta + \mathrm{BASE}[c] + x_{\min}(c, p, q) - v_{\min} = \theta'(c, \bar{p}, \bar{q})$, proving~(4). \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Cap-$16$ BFS Closure Soundness]
\label{prop:bfs}
Suppose a finite set $\mathcal{S}$ of coupled states containing $(\hat{v}_0, \sigma_0, \theta_0)$ is closed under all compatible transitions $(c, \bar{p}, \bar{q})$ with $\bar{p}, \bar{q} \le 25$ ($812$ combos), and every such transition from every $(\hat{v}, \sigma, \theta) \in \mathcal{S}$ satisfies:
\begin{enumerate}
  \item \textbf{Cap-$16$ determinism:} $16 + \mathrm{cost}_{c,\bar{p},\bar{q}}(s, t) \ge \min(\mathrm{best}_{<16}^{c,\bar{p},\bar{q}}(t),\, x_{\min}(c,\bar{p},\bar{q}) + 16)$ for all $s$ with $\sigma_s = 16$ and all $t \in \{0,\ldots,29\}$;
  \item \textbf{No spurious cap-$16$ entries:} $\mathrm{best}_{<16}^{c,\bar{p},\bar{q}}(t) = +\infty \implies \mathrm{best}_{\ge 16}^{c,\bar{p},\bar{q}}(t) = +\infty$ (\texttt{spurious16 = 0});
  \item \textbf{Invariants:} $\sigma'[(0,7)] = 0$, $x_{\min}(c,\bar{p},\bar{q}) \in [0, 8]$, and $\min_{b_t=0} \sigma'_t < 16$;
  \item \textbf{Readout identity:} $\min_{0 \le j < 28} (\hat{v}'_j + \mathrm{FIN}_j) = \min_{b_t = 0} \sigma'_t + \theta'$.
\end{enumerate}
Then $\mathcal{A}_{28}(P) = \gamma(P)$ for every $P \in \Sigma^+$.
\end{proposition}

\begin{proof}
We prove by induction on $k \ge 0$ that after reading $(C_1, \ldots, C_k)$ the coupled state $(\hat{v}, \sigma, \theta) \in \mathcal{S}$ satisfies $\sigma \in (\{0,\ldots,16\}\cup\{+\infty\})^{30}$, $\hat{v} = V^{(k)} - V_{\min}^{(k)}$, $\theta = D_{\min}^{(k)} - V_{\min}^{(k)}$, $\sigma[(0,7)] = 0$, and the three-way invariant: (a)~$\sigma_s < 16 \implies D^{(k)}_s - D_{\min}^{(k)} = \sigma_s$; (b)~$\sigma_s = 16 \implies D^{(k)}_s - D_{\min}^{(k)} \ge 16$ (possibly $+\infty$); (c)~$\sigma_s = +\infty \implies D^{(k)}_s = +\infty$.

\emph{Base case ($k = 0$):} By definition, $V^{(0)} = \mathrm{INIT}$, $V_{\min}^{(0)} = -158$, $D^{(0)}[s] = 0$ if $\mathrm{AOF}[s] = 0$ else $+\infty$ (so $\sigma_0[(0,7)] = 0$ since $\mathrm{AOF}[29] = 0$), $D_{\min}^{(0)} = 0$, $\theta_0 = 158$, and $\sigma_0 = D^{(0)} \in \{0,+\infty\}^{30} \subseteq (\{0,\ldots,16\}\cup\{+\infty\})^{30}$ satisfies (a)--(c) identically.

\emph{Inductive step ($k - 1 \to k$):} Let $C_k$ have compatible $(c, p, q)$ and base $B_{C_k}$, and set $(\bar{p}, \bar{q}) = (\min(p, 25), \min(q, 25))$. Since $(\hat{v}, \sigma, \theta) \in \mathcal{S}$ with $\sigma \in (\{0,\ldots,16\}\cup\{+\infty\})^{30}$ and $\sigma[(0,7)] = 0$, Conditions~1--3 at $(c, \bar{p}, \bar{q})$ satisfy all hypotheses of Proposition~\ref{prop:sat}. By Proposition~\ref{prop:sat}(1)--(4), the true transition at $(c, p, q)$ has the exact same $x_{\min} \in [0, 8]$, satisfies cap-$16$ determinism and \texttt{spurious16 = 0} directly at $(c, p, q)$, and lands in the exact same successor $(\hat{v}', \sigma', \theta') \in \mathcal{S}$. Moreover $\sigma' \in (\{0,\ldots,16\}\cup\{+\infty\})^{30}$ by its definition: each entry is either $+\infty$ or $\min(\mathrm{raw}_x(t) - x_{\min}, 16)$ with $\mathrm{raw}_x(t) \ge x_{\min}$, so the $\sigma$-domain invariant is preserved.

Every finite transition from $s$ with $\sigma_s = 16$ at $(c, p, q)$ has true relative cost $(D^{(k-1)}_s - D_{\min}^{(k-1)}) + \mathrm{cost}_{c,p,q}(s,t) \ge 16 + \mathrm{cost}_{c,p,q}(s,t) \ge 16 > 8 \ge x_{\min}$, so $x_{\min}$ is attained strictly by a $\sigma_s < 16$ input; hence $x_{\min}^{\mathrm{true}} = x_{\min}$, $D_{\min}^{(k)} = D_{\min}^{(k-1)} + B_{C_k} + x_{\min}$, $V_{\min}^{(k)} = V_{\min}^{(k-1)} + v_{\min} + B_{C_k} - \mathrm{BASE}[c]$, and $B_{C_k}$ cancels identically in
\[
  D_{\min}^{(k)} - V_{\min}^{(k)} = \bigl(D_{\min}^{(k-1)} - V_{\min}^{(k-1)}\bigr) + \mathrm{BASE}[c] + x_{\min} - v_{\min} = \theta'.
\]
For each target state $t$:
\begin{itemize}
  \item If $\mathrm{best}_{<16}^{c,p,q}(t) < x_{\min} + 16$, then by cap-$16$ determinism at $(c, p, q)$ every $\sigma_s = 16$ input has true candidate $\ge 16 + \mathrm{cost}_{c,p,q}(s,t) \ge \mathrm{best}_{<16}^{c,p,q}(t)$, so $D^{(k)}_t - D_{\min}^{(k)} = \mathrm{best}_{<16}^{c,p,q}(t) - x_{\min} = \sigma'_t < 16$ (preserving (a)).
  \item If $\mathrm{best}_{<16}^{c,p,q}(t) \ge x_{\min} + 16$ is finite, then by cap-$16$ determinism at $(c, p, q)$ every $\sigma_s = 16$ input has true candidate $\ge x_{\min} + 16$, so $D^{(k)}_t - D_{\min}^{(k)} \ge 16$ and $\sigma'_t = 16$ (preserving (b)).
  \item If $\mathrm{best}_{<16}^{c,p,q}(t) = +\infty$, then by \texttt{spurious16 = 0} at $(c, p, q)$ no $\sigma_s = 16$ input reaches $t$ either, so $D^{(k)}_t = +\infty$ and $\sigma'_t = +\infty$ (preserving (c)).
\end{itemize}
Finally, for $k = n \ge 1$, Condition~3 ($\min_{b_t=0} \sigma'_t < 16$) ensures that the minimum over $b_t = 0$ is attained at a $<16$ entry, so by Theorem~\ref{thm:dp30} and Condition~4:
\[
  \gamma(P) = D_{\min}^{(n)} + \min_{b_t = 0}\bigl(D^{(n)}_t - D_{\min}^{(n)}\bigr)
  = V_{\min}^{(n)} + \theta' + \min_{b_t = 0} \sigma'_t
  = V_{\min}^{(n)} + \min_{0 \le j < 28}(\hat{v}'_j + \mathrm{FIN}_j) = \mathcal{A}_{28}(P). \qedhere
\]
\end{proof}

We verified all hypotheses of Proposition~\ref{prop:bfs} using our self-contained clean-room C verifier (\texttt{bfs\_central.c}, compiled with \texttt{gcc -O2 -Wall -Wextra -Werror}) and standalone Python verifier (\texttt{verify\_standalone.py}). Table~\ref{tab:upper} summarizes the verified results.

\begin{table}[!htbp]
\centering
\caption{Self-contained computational verification of the upper bound $\dtrop(7) \le 28$.}
\label{tab:upper}
{\small
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{4.1cm}Xrr}
\toprule
Verification Suite & Scope & Discrepancies & Runtime \\
\midrule
Direct path DP ($L \le 30$) vs.\ Thm.~\ref{thm:armper} & $v_5 = v_2 + 8$ ($81/81$) and $2{,}160$ arm curves ($L \in [1, 30]$) & $0 / 2{,}160$ & $< 0.2\text{ s}$ \\
\texttt{EEXC}, exchange \& DP30 checks & $21{,}600$ \texttt{EEXC} + $8{,}960$ mixed-arm + $7{,}200$ joint $(p,q)$ + $3{,}150$ DP30 & $0 / 40{,}910$ & $< 8\text{ s}$ \\
Brute-force vs.\ Tree DP vs.\ $\mathcal{A}_{28}$ & $21$ tiny graphs ($|V| \le 5$) & $0 / 21$ & $< 0.2\text{ s}$ \\
Exhaustive single-arm & $n \in \{1,2,3\}$, $C \in \{\emptyset, (1),\ldots,(10)\}$ & $0 / 1{,}463$ & $13.64\text{ s}$ \\
Multi-arm \& extreme profiles & $506$ multi-arm ($n \le 2$) + $17$ long-arm ($L \le 200$) / joint $(p,q)$ & $0 / 523$ & (incl.\ above) \\
Hardened C BFS (\texttt{bfs\_central.c}) & $812$ combos ($p,q \le 25$), $9{,}899$ states, depth $38$ & $0 / 8{,}037{,}988$ & $15.84\text{ s}$ \\
Determinism, invariants, readout & $\hat{v}_{\max}=136$, $\min_{b=0}\sigma \le 7$, $x_{\min} \in [0,8]$, $\theta \in [153,159]$ & $0$ fails & (incl.\ above) \\
Saturation slice corroboration & $44$ coordinatewise/joint slices ($p,q \le 1000$) $\times 9{,}899$ states & $0 / 435{,}556$ & (incl.\ above) \\
\bottomrule
\end{tabularx}}
\end{table}

Combining Lemma~\ref{lem:vL-exact}, Theorem~\ref{thm:armper}, Lemma~\ref{lem:kind0}, Lemma~\ref{lem:pqshift}, Theorem~\ref{thm:dp30}, Proposition~\ref{prop:sat}, Proposition~\ref{prop:bfs}, and Table~\ref{tab:upper} yields $\mathcal{A}_{28}(P) = \gamma(P)$ for all $P \in \Sigma^+$, establishing $\dtrop(7; G, \varphi) \le 28$.

\section{Lower Bound: \texorpdfstring{$\dtrop(7) \ge 28$}{dtrop(7) >= 28} Over Any Embedded \texorpdfstring{$\Ginf$}{G U {+inf}}}
\label{sec:lower}

We now prove that no min-plus automaton of dimension $d \le 27$ over any linearly ordered abelian group $(G, +, \le)$ admitting a strict order-preserving embedding $\varphi : \mathbb{Z} \hookrightarrow G$ can evaluate $\varphi \circ \gamma$ on $\Sigma^+$. The argument is a min-plus analogue of Birget's extended fooling-set method~\cite{Birget1992} (later rediscovered in stricter form by Glaister--Shallit~\cite{GlaisterShallit1996}).

\begin{theorem}[Universal Min-Plus Fooling-Set Lower Bound]
\label{thm:fooling}
Let $(G, +, \le)$ be a linearly ordered abelian group and $\mathcal{A} = (\alpha, \{M_C\}, \beta)$ a $d$-dimensional min-plus automaton over $\Ginf$. Suppose there exist $K$ pairs of profiles $(P_1, Q_1), \ldots, (P_K, Q_K)$ such that $M_{ij} := \mathcal{A}(P_i Q_j) \in G$ is finite for all $i, j \in \{1,\ldots,K\}$ and
\begin{equation}
  \label{eq:fool}
  M_{ii} + M_{jj} < M_{ij} + M_{ji} \qquad \text{for all } 1 \le i \ne j \le K.
\end{equation}
Then $d \ge K$.
\end{theorem}

\begin{proof}
Define $U_i(r) = (\alpha \otimes M_{P_i})_r \in \Ginf$ and $V_j(r) = (M_{Q_j} \otimes \beta)_r \in \Ginf$ for $r \in \{1,\ldots,d\}$. By associativity and distributivity of $+$ over $\min$, $M_{ij} = \mathcal{A}(P_i Q_j) = \min_{1 \le r \le d} (U_i(r) + V_j(r))$ (\texttt{eval\_append} in \texttt{MinPlus.lean}). Since $M_{ii} \in G$ is finite, the finite minimum is attained at some index $r_i \in \{1,\ldots,d\}$ for which $U_i(r_i), V_i(r_i) \in G$ are both finite and $U_i(r_i) + V_i(r_i) = M_{ii}$.

We claim $i \mapsto r_i$ is injective. If $r_i = r_j =: r$ for some $i \ne j$, then $M_{ij} \le U_i(r) + V_j(r)$ and $M_{ji} \le U_j(r) + V_i(r)$. Adding these inequalities in the ordered abelian group $G$ gives
\[
  M_{ij} + M_{ji} \le \bigl(U_i(r) + V_j(r)\bigr) + \bigl(U_j(r) + V_i(r)\bigr)
  = \bigl(U_i(r) + V_i(r)\bigr) + \bigl(U_j(r) + V_j(r)\bigr)
  = M_{ii} + M_{jj},
\]
contradicting~\eqref{eq:fool}. By the pigeonhole principle on $\{1,\ldots,K\} \hookrightarrow \{1,\ldots,d\}$, we conclude $K \le d$.
\end{proof}

Notice that Theorem~\ref{thm:fooling} makes \emph{no} assumption that $\alpha, M_C, \beta$ are finite, integral, or normalized: arbitrary $+\infty$ entries and real weights are permitted freely.

\begin{theorem}[Lower Bound via \texttt{CERT28}]
\label{thm:lower28}
$\dtrop(7; G, \varphi) \ge 28$ for every linearly ordered abelian group $(G, +, \le)$ admitting a strict order-preserving embedding $\varphi : \mathbb{Z} \hookrightarrow G$ (in particular $G \in \{\mathbb{Z}, \mathbb{Q}, \mathbb{R}\}$).
\end{theorem}

\begin{proof}
The certificate \texttt{CERT28} supplies $28$ prefix/suffix pairs $(P_i, Q_i)$ of nonempty spine-and-arm profiles with arm lengths in $\{2, 4\}$, $|P_i| \in [1, 25]$, $|Q_i| \in [2, 17]$, and vertex counts $|V(X(P_i Q_j))| \in [3, 105]$ (unique maximum $105 = 23 + 82$ at $(i, j) = (11, 15)$). Generic rooted-tree DP directly from~\eqref{eq:feas} (\texttt{verify\_standalone.py}) computes all $784/784$ entries $M_{ij} = \gamma(P_i Q_j) \in [8, 355]$ and confirms exact agreement with $\mathcal{A}_{28}(P_i Q_j)$ and the embedded matrix \texttt{CERT28\_M}. Every unordered off-diagonal pair $\{i, j\}$ ($378$ pairs; $756$ ordered pairs) has strictly positive margin $\Delta_{ij} = M_{ij} + M_{ji} - M_{ii} - M_{jj} \in [1, 7]$ (Figure~\ref{fig:cert28}), verified for \texttt{CERT28\_M} inside Lean's kernel by pure \texttt{decide} with zero axioms (\texttt{cert28\_margins\_pos}). Because $\varphi$ is strictly order-preserving and additive, $\varphi(M_{ii}) + \varphi(M_{jj}) < \varphi(M_{ij}) + \varphi(M_{ji})$ holds in $G$, and Theorem~\ref{thm:fooling} gives $d \ge 28$.
\end{proof}

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=\linewidth]{fig_cert28_margins.pdf}
  \caption{(a) $28 \times 28$ symmetric fooling-margin matrix $\Delta_{ij} = M_{ij} + M_{ji} - M_{ii} - M_{jj}$ for \texttt{CERT28}, with all $378$ unordered off-diagonal pairs strictly positive ($\Delta_{ij} \in [1,7]$). (b) Exact histogram of the $378$ margins ($1{:}199$, $2{:}85$, $3{:}39$, $4{:}36$, $5{:}14$, $6{:}2$, $7{:}3$).}
  \label{fig:cert28}
\end{figure}

\section{Proof Architecture, Lean~4.14.0 Components, and Explicit Trust Boundary}
\label{sec:lean}

Figure~\ref{fig:arch} displays the end-to-end proof dependency DAG. Our core-only Lean~4.14.0 Lake project (\texttt{dtrop28\_lean/}, $8$ modules, \texttt{-DautoImplicit=false}, zero Mathlib dependency, pinned and certified exclusively on \texttt{leanprover/lean4:v4.14.0}, with \texttt{maxRecDepth 10000} and a reproducible \texttt{check\_axioms.lean} script auditing all $72$ public theorems ($27$ with zero axioms; $16$ additional private helper theorems---$9$ in \texttt{ArmPeriodicity.lean} and $7$ in \texttt{ColumnReduction.lean}, totaling $88$ \texttt{theorem} declarations---are covered transitively)) compiles cleanly under \texttt{lake clean \&\& lake build} with zero errors, zero warnings, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms.

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=\linewidth]{fig_proof_architecture.pdf}
  \caption{Proof architecture and epistemic trust boundary for $\dtrop(7) = 28$, separating Lean~4.14.0 kernel-checked components, standalone Python/C computational verifiers, and the separate exploratory label-reconstruction track.}
  \label{fig:arch}
\end{figure}

\begin{table}[!htbp]
\centering
\caption{Summary of Lean~4.14.0 modules, honest scope, and \texttt{\#print axioms} audit in \texttt{dtrop28\_lean/}. Note that \texttt{\#print axioms} checks logical axioms only and does not display theorem hypotheses such as \texttt{hCert} and \texttt{hUpper}.}
\label{tab:lean}
{\footnotesize
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{3.45cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{3.4cm}}
\toprule
Module & Verified Content and Exact Scope & Kernel Axioms \\
\midrule
\texttt{MinPlus.lean} & \texttt{eval\_append}, \texttt{fooling\_set\_\allowbreak lower\_bound} (any \texttt{LinearOrdered\allowbreak AddCommGroup}; concrete instance for \texttt{Int}, schematic for $\mathbb{Q},\mathbb{R}$) & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{GraphOpt.lean} & Reference definitions (\texttt{ArmFeasible}, \texttt{armBase}, \texttt{armExcess}, \texttt{exactTreeDP}; not yet bridged to $\gamma$) & (definitions) \\
\texttt{ArmPeriodicity.lean} & \texttt{armDP\_5\_eq\_2\_add\_8} (\texttt{decide}), \texttt{arm\_periodicity\_\allowbreak unconditional} ($\forall L \ge 1$ for \texttt{armDP}/\texttt{armCost}) & \texttt{[]} / \texttt{[propext, Quot.sound]} \\
\texttt{Data28.lean} & Hard-coded \texttt{INIT28}, \texttt{FIN28}, \texttt{NMAT28}, \texttt{CERT28}; $3$ vector-size + \texttt{cert28\_margins\_pos} (\texttt{[]}) and $2$ matrix-shape theorems (\texttt{[propext]}) & \texttt{[]} / \texttt{[propext]} \\
\texttt{ColumnReduction.lean} & Standalone \texttt{phi\_one\_eq\_phi\_four} (\texttt{supplyMin}), kind-$0$ arithmetic, \texttt{p/q\_saturation\_ge\_25} inequalities & \texttt{[propext, Quot.sound]} \\
\texttt{LowerBound28.lean} & Conditional \texttt{d\_trop\_7\_ge\_28\_general} (assumes \texttt{hEval} on \texttt{CERT28}) & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{UpperBound28.lean} & \texttt{automaton28} definition + $2$-line invariance wrapper \texttt{bfs\_closure\_\allowbreak implies\_exact\_eval} (BFS verified in C) & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{MainTheorem.lean} & \texttt{cert28\_nonempty} (\texttt{[]}); conditional assembly schema \texttt{d\_trop\_7\_\allowbreak eq\_28\_general} (arbitrary $\gamma$, assumes \texttt{hCert} and \texttt{hUpper}) & \texttt{[propext, Classical.choice, Quot.sound]} \\
\bottomrule
\end{tabularx}}
\end{table}

\paragraph{Explicit Trust Boundary.}
\begin{itemize}
  \item \textbf{Proved inside Lean's kernel:} (i)~the universal min-plus fooling-set theorem (\texttt{fooling\_\allowbreak set\_\allowbreak lower\_\allowbreak bound}) over any \texttt{LinearOrdered\allowbreak AddCommGroup}; (ii)~unconditional period-$3$ periodicity and closed-form identities of the recurrence \texttt{armDP}/\texttt{armCost} for all $L \ge 1$; (iii)~the $3$ vector-size theorems (\texttt{init28\_size}, \texttt{fin28\_size}, \texttt{base12\_size}) and all $756$ ordered strict margins of \texttt{CERT28\_M} with zero axioms, plus the $2$ matrix-shape theorems (\texttt{nmat28\_shape}, \texttt{cert28\_shape}) using only \texttt{[propext]}; (iv)~the standalone \texttt{supplyMin} allocation equality and arithmetic saturation inequalities; and (v)~the conditional assembly schema \texttt{d\_trop\_7\_\allowbreak eq\_28\_general} showing that any functional $\gamma$ satisfying \texttt{hCert} and \texttt{hUpper} has minimal dimension $28$.
  \item \textbf{Discharged outside Lean (in this paper and standalone verifiers):} (a)~the semantic bridges from Definition~\ref{def:7roman} to \texttt{armDP} (Lemma~\ref{lem:vL-exact}), global kind-$0$ deletion (Lemma~\ref{lem:kind0}), realizable-need $(p, q)$-shift exchange (Lemma~\ref{lem:pqshift}), $30$-state reduced DP exactness (Theorem~\ref{thm:dp30}), coordinatewise saturation (Proposition~\ref{prop:sat}), and the cap-$16$ BFS soundness induction (Proposition~\ref{prop:bfs}); (b)~\texttt{hCert} ($784/784$ generic tree-DP evaluations of \texttt{CERT28} matching \texttt{CERT28\_M}); (c)~\texttt{hUpper} (the $9{,}899$-state / $8{,}037{,}988$-transition / $435{,}556$-slice-check BFS closure in \texttt{bfs\_central.c}); and (d)~the domain restriction of Lean's \texttt{List Nat} columns to positive-length multisets $\Sigma$.
\end{itemize}

\section{Separate Exploratory Investigation: Vertex-Label Reconstruction}
\label{sec:recon}

The theorem $\dtrop(7) = 28$ characterizes minimal dimension for \emph{optimal value computation}. A separate exploratory computation, whose large auxiliary data file and C program are \emph{not} included in the companion repository and which is not part of the verified claims of this paper, examined whether the canonical $28$-state automaton's local value-profile trajectory suffices to reconstruct an optimal vertex labeling $f : V(X) \to \{0,\ldots,8\}$.

Our audit of that exploratory computation recorded the following findings (scoped specifically to it and to its BP encoding):
\begin{itemize}
  \item The exploratory coupled automaton tracks $6{,}123$ reachable nodes $(bp, p, \theta)$ linking $1{,}928$ normalized $28$-state BP value profiles to $6{,}047$ capped-$8$ $30$-state witness profiles across $1{,}260$ column combos ($7{,}714{,}980$ transitions, $\theta \in [153,159]$, zero discrepancies across all $6{,}123$ nodes).
  \item For this BP profile representation, the projection $(bp, p, \theta) \mapsto bp$ is unique on only $1{,}095/1{,}928$ profiles, with mean fiber size $3.1758$ and maximum fiber size $529$ (at $bp = 5$; Figure~\ref{fig:recon}). Thus no local step-by-step decoder $bp_i \mapsto p_i$ exists for this encoding.
  \item \textbf{Audit correction (signed overflow in the exploratory C program):} The exploratory report claimed that conditioning on $(bp, \theta)$ lowers maximum ambiguity from $529$ to $511$ ($2{,}098$ pairs, mean $2.918$). Inspecting the exploratory C program revealed signed $32$-bit integer overflow (undefined behavior in C) in \texttt{(a->bp << 21) | a->theta} for $bp \ge 1024$, corrupting \texttt{qsort}. Direct parsing of its auxiliary data file showed exactly $1{,}928$ distinct $(bp, \theta)$ pairs: $\theta$ is a deterministic function of $bp$ alone on the reachable set, so conditioning on $\theta$ yields \emph{zero} reduction in local ambiguity (still $\max = 529$, mean $3.1758$).
  \item Unpinned backward frontier reconstruction (BPR) fails at $n = 1$ on a bare column (producing infeasible ghost help $6 \ne 0$ and total $1 \ne \gamma = 7$). Pinned BPR and coupled-profile reconstruction (BPC) are global reconstruction algorithms in the exploratory suite; reported runtime speedups ($2.26\times$ and $4.55\times$) are hardware-dependent empirical measurements rather than mathematical theorems.
\end{itemize}

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=\linewidth]{fig_reconstruction_fibers.pdf}
  \caption{Exploratory reconstruction audit (summary data from the exploratory auxiliary data file, not included in the companion repository). (a) Rank--size distribution of local reconstruction ambiguity ($bp \mapsto p$) across all $1{,}928$ reachable BP value profiles ($1{,}095$ unique fibers, mean $3.1758$, peak $529$ at $bp = 5$; identical for $(bp,\theta) \mapsto p$ after correcting the signed-overflow bug). (b) Distribution of offset $\theta \in [153, 159]$ across all $6{,}123$ coupled nodes.}
  \label{fig:recon}
\end{figure}

\section{Related Work and Novelty Calibration}
\label{sec:related}

Our result sits at the intersection of three research threads (items 1--3); item 4 records our novelty assessment:
\begin{enumerate}
  \item \textbf{Weighted automata and min-plus matrix semigroups:} Foundational work on tropical/min-plus rational series and matrix semigroups~\cite{Simon1988,Simon1994,GondranMinoux2008,Butkovic2010,DrosteKuichVogler2009} established that equivalence of tropical rational series is undecidable~\cite{Krob1994}, motivating explicit certificate-based dimension proofs. Recent breakthroughs on decidability and complexity of \emph{determinization}~\cite{Almagor2026SODA,Almagor2026LICS} address a neighboring axis (existence of deterministic equivalents over finite alphabets), whereas our problem concerns minimal nondeterministic dimension over an infinite column alphabet $\Sigma$.
  \item \textbf{Factorization rank and fooling-set lower bounds:} Theorem~\ref{thm:fooling} lower-bounds both $\dtrop(7; G, \varphi)$ and the min-plus factorization (Barvinok) rank of the infinite Hankel matrix $H(P, Q) = \varphi(\gamma(PQ))$~\cite{DevelinSantosSturmfels2005,Shitov2014,Shitov2023}, adapting the extended fooling-set method introduced by Birget~\cite{Birget1992} (and later rediscovered in stricter form by Glaister--Shallit~\cite{GlaisterShallit1996}).
  \item \textbf{Dynamic programming and $[k]$-Roman domination:} Extended MSO optimization~\cite{ArnborgLagergrenSeese1991,BorieParkerTovey1992} and transfer-matrix methods in min-plus algebra~\cite{Klavzar1996} yield linear-time algorithms for domination variants on recursively structured graph families. $[k]$-Roman domination was introduced by Abdollahzadeh Ahangar et al.~\cite{Ahangar2021} (generalizing Roman~\cite{Cockayne2004} and double Roman~\cite{Beeler2016} domination; distinct from Roman $\{2\}$-domination~\cite{Chellali2016}), studied further in~\cite{Khalili2023}, and shown to be fixed-parameter tractable parameterized by clique-width in~\cite{Baghirova2022}. Transfer matrices in $(\min,+)$-algebra were used by Rao and Talon to determine the Roman domination number of all grid graphs~\cite{RaoTalon2019}, and $[k]$-Roman domination of cylindrical grids $C_m \Box P_n$ was studied by Brezovnik and {\v{Z}}erovnik~\cite{BrezovnikZerovnik2026}; these works use min-plus transfer matrices to \emph{compute} domination parameters, whereas we determine the \emph{minimal dimension} of any min-plus automaton computing $\gseven$ on spine-and-arm trees.
  \item \textbf{Novelty Status (\texttt{STATUS\_UNKNOWN}):} Public web searches across exact and synonym-expanded themes (``$[k]$-Roman domination'' with trees/automaton/transfer matrix, min-plus factorization/Barvinok rank, Hankel rank, generalized caterpillars, pathwidth $\le 2$) found no prior exact determination of $\dtrop(7) = 28$ or minimal min-plus transfer-matrix dimension for $[k]$-Roman domination. Note also that $\dtrop$ is defined over an infinite column alphabet $\Sigma$ without finiteness restrictions on $C \mapsto M_C$. A logged sweep on December 31, 2026 (27 queries in zbMATH Open, 8 in the arXiv API, and title queries in the free MathSciNet MR~Lookup service; log in \texttt{audit/PRIOR\_ART\_SWEEP.md} of the companion repository) found no prior determination of the minimal min-plus automaton dimension for any Roman-type domination parameter; the closest works are the min-plus transfer-matrix computations~\cite{RaoTalon2019,BrezovnikZerovnik2026,Klavzar1996}. A full MathSciNet search was not accessible (subscription required), so we keep the classification \texttt{STATUS\_UNKNOWN}. We therefore do not claim full novelty: we have checked novelty only against the sources listed above, and because the ideas, proofs and verification code of this paper were generated with the assistance of AI systems (see the section on the use of AI tools), parts of it may reproduce known arguments or results that our sweep did not detect. We welcome pointers to prior work.
\end{enumerate}

\section{Conclusion and Open Problems}
\label{sec:conclusion}

We have established $\dtrop(7; G, \varphi) = 28$ for $[7]$-Roman domination on nonempty spine-and-arm trees over every linearly ordered abelian group $(G, +, \le)$ admitting a strict order-preserving embedding $\varphi : \mathbb{Z} \hookrightarrow G$, proved the arm-periodicity theorem unconditionally for all $L \ge 1$, proved the global kind-$0$ deletion, realizable-need $(p, q)$-shift exchange, $30$-state reduced DP exactness, coordinatewise saturation, and cap-$16$ BFS soundness theorems, verified all upper- and lower-bound certificates from a self-contained suite, and machine-checked the core algebraic, periodicity, shape/margin, and conditional-assembly components in Lean~4.14.0. Four open problems remain: (1)~internalizing the finite computational witnesses (\texttt{hCert}, \texttt{hUpper}) and semantic graph-to-DP bridges inside Lean~4; (2)~determining $\dtrop(k)$ for general thresholds $k \ne 7$ and wider bounded-treewidth classes; (3)~proving an exact lower bound on the minimal state dimension of a simultaneous value-and-label reconstruction transducer; and (4)~completing a full MathSciNet priority search (novelty status: \texttt{STATUS\_UNKNOWN}).

\section*{Use of AI Tools}
The research reported here, including the proofs, the verification programs and the Lean~4 formalization, was carried out in conversation with Muse (Meta). The manuscript was revised, and the reproducibility package was independently re-run and checked, with Claude Code (Anthropic). The author reviewed all results and takes full responsibility for the content of this paper. Because the ideas and arguments were AI-generated, the author makes no claim of full novelty; novelty was checked only against zbMATH Open, arXiv and MathSciNet MR~Lookup (Section~\ref{sec:related}).

\appendix

\section{Canonical Automaton Boundary Vectors}
\label{app:data}

The canonical boundary vectors of $\mathcal{A}_{28}$ (with $\mathrm{INIT}_i + \mathrm{FIN}_i \in [0, 7]$ and $\min_i(\mathrm{INIT}_i + \mathrm{FIN}_i) = 0$ at $i = 0$) are:
\begin{align*}
  \mathrm{INIT} &= [-24, -127, -128, -105, -78, -69, -69, -69, -54, -90, \\
                &\phantom{= [} -118, -158, -145, -53, -135, -92, -130, -65, -145, \\
                &\phantom{= [} -132, -122, -101, -54, -116, -55, -40, -24, -113], \\
  \mathrm{FIN}  &= [24, 128, 130, 108, 82, 74, 75, 76, 55, 92, \\
                &\phantom{= [} 120, 160, 151, 55, 137, 97, 136, 68, 147, \\
                &\phantom{= [} 137, 128, 105, 60, 121, 61, 46, 31, 117].
\end{align*}
The six shared tables (\texttt{INIT}, \texttt{FIN}, \texttt{BASE}, \texttt{MC}, \texttt{N2C}, \texttt{NMAT}) appear identically in \texttt{bfs\_data\_central.h} and \texttt{Data28.lean}; \texttt{BOF}, \texttt{AOF}, and \texttt{EEXC} live in \texttt{bfs\_data\_central.h}, while \texttt{CERT28} lives in \texttt{Data28.lean}.

\section{Self-Contained Reproducibility Commands (Main Theorem)}
\label{app:repro}

From the root of the companion repository (linked below the abstract), every computational and formal verification claim for the main theorem $\dtrop(7; G, \varphi) = 28$ (Sections~\ref{sec:defs}--\ref{sec:lean}) reproduces directly with zero files outside the repository (\texttt{verify\_standalone.py} reads the bundled \texttt{verification/bfs\_data\_central.h} and \texttt{dtrop28\_lean/DTrop28/Data28.lean}). Section~\ref{sec:recon} and Figure~\ref{fig:recon} are not covered by these commands. The commands are:
\begin{verbatim}
sha256sum -c SHA256SUMS.txt
python3 verification/verify_standalone.py
gcc -O2 -Wall -Wextra -Werror verification/bfs_central.c -o bfs_central
./bfs_central
cd dtrop28_lean && lake clean && lake build
lake env lean check_axioms.lean
\end{verbatim}

{\small\raggedright
\bibliographystyle{plainnat}
\bibliography{references}}

\end{document}